\documentclass[11pt,letterpaper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,microtype,amsmath,amssymb,amsthm,mathtools}
\usepackage[margin=1in]{geometry}
\usepackage{xcolor,enumitem}
\definecolor{ink}{HTML}{143E58}
\usepackage[colorlinks=true,allcolors=blue!50!black,bookmarksnumbered=true,
 pdftitle={Sparse reconstruction of Laurent polynomial periods and Mellin integrals},
 pdfauthor={Christopher D. Long}]{hyperref}
\setlist{itemsep=2pt,topsep=4pt}
\setlist[enumerate]{label=\textup{(\roman*)},leftmargin=2em}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{proposition}[theorem]{Proposition}
\theoremstyle{remark}
\newtheorem{example}[theorem]{Example}

\newcommand{\R}{\mathbb R}\newcommand{\Z}{\mathbb Z}
\newcommand{\C}{\mathbb C}
\newcommand{\CT}{\operatorname{CT}}
\newcommand{\vol}{\operatorname{vol}}

\newcommand{\arx}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newcommand{\dd}{\,d}
\title{Sparse reconstruction of Laurent polynomial periods and Mellin integrals}
\author{Christopher D. Long}
\date{}
\begin{document}
\maketitle
\begin{abstract}
Let $f$ and $g$ be Laurent polynomials with positive coefficients whose Newton polytopes contain the origin in their interiors. If the constant terms of $f^n$ and $g^n$ agree and are positive for infinitely many common indices, then they agree for every index. Equivalently, the distributions of $f$ and $g$ on the positive orthants agree for logarithmic volume normalized by the lattices generated by their supports. Agreement of the corresponding Mellin or Laplace integrals at any infinite set of positive arguments also suffices. We compare the torus and real integrals by a local change of contour and recover all constant terms from leading Mellin poles. For fixed supports, unequal sequences have a first asymptotic discrepancy of uniformly bounded order. Applications include finite-range lattice walks and reconstruction of Feynman periods and Hepp bounds from arbitrary infinite subsequences of the Martin sequence.
\end{abstract}

\section{Introduction}

How many return probabilities of a lattice walk does one need to know in order to determine the others? For a finite step distribution with generating Laurent polynomial $f$, the probability of return at time $n$ is the constant term of $f^n$. A walk with steps $1$ and $-1$ never returns at odd times, whatever the probabilities. Once we exclude observations of zero, there is a simple answer. Any infinite set of exact observations, with the times specified, determines all the return probabilities. There is no density requirement on the set of times.

\subsection{Statement}
Write
\[
 f(x)=\sum_{a\in A}c_a x^a,\qquad
 A\subset\Z^d\ \text{finite},\quad c_a>0,\qquad P_f=\operatorname{conv}A.
\]
Unless specified otherwise $d\ge1$ and $0\in\operatorname{int}P_f$ in the ambient space. Put $L_f=\sum_{a\in A}\Z a$ and $\ell_f=[\Z^d:L_f]$. Define
\begin{align}
 C_f(n)&=\CT f^n \qquad (n=0,1,\ldots),\nonumber\\
 \nu_f(B)&=\ell_f\vol\{y\in\R^d:f(e^y)\in B\},\label{eq:measure}\\
 Z_f(s)&=\int u^{-s}\dd\nu_f(u),\qquad
 K_f(t)=\int e^{-tu}\dd\nu_f(u)\qquad(s,t>0).\nonumber
\end{align}
Exponentiation is coordinatewise, $B$ is Borel, and volume is Lebesgue measure. Here $\CT$ extracts the coefficient of $x^0$. The factor $\ell_f$ makes the measure intrinsic. Writing the exponents in a basis of $L_f$ changes the logarithmic coordinates by the transpose of the basis matrix, with absolute determinant $\ell_f$. This leaves every constant term unchanged.

A second lattice will enter the proof. Differences of exponents control the possible return times. The distinction matters even for $x+x^{-1}$, whose exponents generate $\Z$ but whose differences generate $2\Z$. We keep these two indices separate throughout.

\newpage
\begin{theorem}[Sparse reconstruction]\label{th:main}
For two such polynomials, possibly in different dimensions, the following conditions are equivalent.
\begin{enumerate}
\item $C_f(n)=C_g(n)>0$ for infinitely many positive integers $n$.
\item $C_f(n)=C_g(n)$ for all $n\ge0$.
\item $\nu_f=\nu_g$.
\item $Z_f(s)=Z_g(s)$ for infinitely many distinct real $s>0$.
\item $K_f(t)=K_g(t)$ for infinitely many distinct real $t>0$.
\end{enumerate}
Each condition forces the dimensions to coincide and gives equality of both transforms at every positive argument.
\end{theorem}

For example, the sparse observations may lie at factorial indices whenever those entries are positive. For the two integral transforms, the observations may tend to zero. Neither the support nor its ambient lattice index need be determined. Substitution $x\mapsto x^k$ in one variable, with $k$ a positive integer, preserves the constant terms and divides the unnormalized real integrals by $k$.

The theorem concerns exact equality. We also give a finite-order separation result for fixed supports in Section~\ref{sec:jet}. It gives no practical sampling bound. In Section~\ref{sec:graphs} we apply the theorem to two questions about graph periods. The hypotheses there are verifiable by graphic ranks.

\subsection{Prior work and scope}
Zhou \cite[Theorem 1.1]{Zhou} recovers symmetric walks on $\Z$ with generating support under an exponential tail hypothesis. Larsen \cite[Section~2]{Larsen} relates the asymptotics of an exponential generating function on the circle to those of a real Laplace integral by Wick rotation. He recovers a convergent expansion for a density given by two inverse branches. His Theorem~1.2 identifies primitive centered finite-range walks up to reflection under a degree restriction. The recent preprint \cite[Theorem 1]{Codex} treats infinitely many positive coincidences for centered one-dimensional walks with indecomposable rational step functions, including the exceptional degrees. Its conclusion identifies the step law up to reflection.

Our analytic argument extends Larsen's idea. We work directly with powers, retain every saddle phase, and continue the density of real log-levels in arbitrary dimension. We recover the sequence even for decomposable polynomials. The distinction between recovering the sequence and recovering the walk is essential. Belmans, Galkin and Mukhopadhyay \cite[Definition 1.1, (6)--(7), Theorem A]{BGM} consider these three integral and discrete invariants and construct higher-dimensional examples with equal invariants and affinely inequivalent Newton polytopes. We prove the equivalence of the invariants with the normalization \eqref{eq:measure}, including sparse data.

The meromorphic continuation used below belongs to the theory of Euler--Mellin integrals \cite{NP,BFP}. The leading coefficient at zero is the polar-volume formula of stringy integrals \cite[Claim 1]{AHL}. We give a direct proof which extracts the coefficient at every nonpositive integer and also controls vertical growth. For graphs, Panzer \cite{Panzer} relates the Hepp bound to a polar volume. Panzer and Yeats \cite[p.~9, after Conjecture~1.10]{PY} announce reconstruction of the period and Hepp bound from the Martin sequence in work with Brown. Panzer's slides \cite[pp.~10--11, 35, 40--43]{Slides} display the diagonal leading-pole identity, state the reconstruction question for normalized Martin data and present the graph Mellin family. Our graph application gives an argument for the sparse version and makes no claim of priority for the announced implication. A preliminary version of the argument for full difference lattice appeared in \cite{Notes}.

\subsection{Plan of proof}
The expansions at infinity of the powers on the torus and of the real Mellin integral determine the same convergent germ, up to a lattice factor and alternating signs. Equality of germs forces proportionality of real measures. The leading poles at zero and at negative integers eliminate the proportionality constant from the recovered sequence. Eventual positivity on the allowed indices then fixes the lattice factor. For Laplace data near zero, a first unequal pole would leave a nonzero polynomial in $\log t$ as a leading term.

\section{Real levels and the torus integral}\label{sec:real}

\subsection{The minimum and its level density}
Let $F(y)=\log f(e^y)$ and $h(y)=\max_{a\in A}\langle a,y\rangle$. Since $P_f$ contains a ball about zero,
\[
 F(y)\ge h(y)+\log\min_a c_a\ge c|y|-C
\]
for some $c>0$ and $C$. In particular the measures in \eqref{eq:measure} are locally finite, and the two integrals converge and are holomorphic for parameters of positive real part, by domination on compact sets. The Hessian of $F$ is the covariance matrix of the exponents with probabilities $c_a e^{\langle a,y\rangle-F(y)}$. Its quadratic form in a direction $v$ vanishes only if $\langle a,v\rangle$ is constant on $A$, hence only if $v=0$. There is a unique minimizer $y_0$. Write
\[
 \mu=\mu_f=f(e^{y_0}),\qquad G(y)=F(y_0+y)-\log\mu,\qquad \alpha=d/2 .
\]
Thus $G$ is strictly convex, $G(0)=0$ and $\nabla G(0)=0$.

\begin{lemma}\label{lem:rho}
The image of $\ell_f\dd y$ under $G$ has a real analytic density $\rho_f$ on $(0,\infty)$ with a convergent expansion
\begin{equation}\label{eq:germ}
 \rho_f(u)=u^{\alpha-1}\sum_{j\ge0}b_j u^j,\qquad b_0>0,
\end{equation}
for all sufficiently small $u>0$. There is no mass at zero.
\end{lemma}
\begin{proof}
On each ray in direction $\omega\in S^{d-1}$, the function $r\mapsto G(r\omega)$ has positive derivative at every $r>0$ and tends to infinity. The radius on the level $u>0$ is analytic in $u$ and $\omega$ by the implicit function theorem. The sublevel volume is $\ell_f/d$ times the sphere integral of its $d$th power. For each fixed positive level, compactness gives a finite cover by analytic coordinate charts and a common complex disc in $u$ on which the local functions are bounded after shrinking the charts. Thus the integral is analytic in $u$. Its derivative is the density. The minimum is a single point.

For a direct description at zero use the holomorphic logarithm near the minimum and write
\[
 G(z\omega)=z^2 H_\omega(z),\qquad H_\omega(0)=
 \tfrac12\omega^{\mathsf T}F''(y_0)\omega>0 .
\]
With the positive square root at zero, $w=z\sqrt{H_\omega(z)}$ has a holomorphic inverse $z=R_\omega(w)$ on a common small disc. Indeed the derivatives at zero are bounded away from zero and all power series are locally uniform by compactness. Define
\[
 B(w)=\ell_f\int_{S^{d-1}} R_\omega(w)^{d-1}R_\omega'(w)\dd\omega ,
\]
using ordinary surface measure (counting measure for $d=1$). From $R_{-\omega}(-w)=-R_\omega(w)$ we obtain $B(-w)=(-1)^{d-1}B(w)$. Its first term in degree $d-1$ has positive coefficient. Real radial substitution gives $\rho_f(u)=B(\sqrt{u})/(2\sqrt{u})$, as desired.
\end{proof}

Consequently the Mellin integral satisfies
\begin{equation}\label{eq:real}
 \mu^s Z_f(s)=\int_0^\infty e^{-su}\rho_f(u)\dd u
 \sim s^{-\alpha}\sum_{j\ge0} \Gamma(\alpha+j)b_j s^{-j}
 \qquad(s\to+\infty).
\end{equation}
Here and below truncating after $j=N$ gives an error $O(s^{-\alpha-N-1})$ after the indicated exponential normalization. Indeed, on a small fixed interval the error in \eqref{eq:germ} is bounded by a constant times $u^{\alpha+N}$. The integral away from zero is exponentially small by comparison with the integral at $s=1$. The same argument applies to the tails of individual monomials.

\subsection{Lattice factors}
Let $D_f$ be the lattice generated by $a-b$ for $a,b\in A$ and put
\[
 p_f=[L_f:D_f],\qquad q_f=[\Z^d:D_f]=\ell_f p_f.
\]
The differences span $\R^d$. The finite group $L_f/D_f$ is cyclic since every $a\in A$ has the same class and these classes generate the group. The sum of $n$ exponents can be zero only if $p_f\mid n$.

\begin{proposition}[Comparison of the expansions]\label{prop:torus}
Along the multiples of $p_f$,
\begin{equation}\label{eq:ct}
 \mu^{-n} C_f(n)
 \sim \frac{p_f}{(2\pi)^d} n^{-\alpha}
 \sum_{j\ge0}(-1)^j\Gamma(\alpha+j)b_j n^{-j}.
\end{equation}
All sufficiently large multiples have positive constant term.
\end{proposition}
\begin{proof}
Set $\pi_a=c_a e^{\langle a,y_0\rangle}/\mu$. Fourier orthogonality gives
\[
 \mu^{-n} C_f(n)=(2\pi)^{-d}\int_{\R^d/2\pi\Z^d}
 \left(\sum_{a\in A}\pi_a e^{i\langle a,\theta\rangle}\right)^n\dd\theta .
\]
The $\pi_a$ are positive and sum to one. Equality in the triangle inequality occurs precisely where $e^{i\langle v,\theta\rangle}=1$ for every $v\in D_f$. There are $q_f$ such points, as seen using a basis matrix of $D_f$ and the volume of its fundamental parallelepiped. Translation by any one of them multiplies the sum by a phase whose $p_f$th power is one. For $p_f\mid n$ the integrals over identical small balls at all these points coincide. The complement contributes $O(e^{-\eta n})$ for some $\eta>0$.

In the ball of radius $\epsilon$ at zero the integrand is $\exp(nG(i\theta))$. We rotate the radial coordinate after making the exact quadratic change used in Lemma~\ref{lem:rho}. At fixed $\omega$ put $z=ir$, $w=z\sqrt{H_\omega(z)}$. Then
\begin{equation}\label{eq:arc}
 \int_0^\epsilon e^{nG(ir\omega)}r^{d-1}\dd r
 = i^{-d}\int_0^{w_\omega} e^{nw^2}
 R_\omega(w)^{d-1}R_\omega'(w)\dd w,
 \qquad w_\omega=i\epsilon\sqrt{H_\omega(i\epsilon)}.
\end{equation}
All curves lie in the inverse disc if $\epsilon$ is small. The imaginary part of $w_\omega$ is bounded below by a fixed positive multiple of $\epsilon$ and its real part is $O(\epsilon^2)$ uniformly. Choose $a>0$ smaller than half the lower bound for the imaginary parts. Take $a$ proportional to $\epsilon$. For small $\epsilon$ the whole segment from $ia$ to $w_\omega$ has $|\Re w|\le a/2$ and $\Im w\ge a$, so $\Re(w^2)\le -a^2/2$. Cauchy's theorem replaces the path by $[0,ia]$ and this segment, the latter giving an exponentially small error uniformly in $\omega$.

\newpage
On $[0,ia]$ put $w=iv$. Integrating \eqref{eq:arc} in $\omega$, the contribution of the ball is
\[
 \frac{i^{1-d}}{\ell_f}\int_0^a e^{-nv^2}B(iv)\dd v+O(e^{-\eta' n})
 =\frac1{\ell_f}\int_0^{a^2} e^{-nu}u^{\alpha-1}
       \sum_{j\ge0}(-1)^j b_j u^j\dd u+O(e^{-\eta' n})
\]
for some $\eta'>0$. We used $B(w)=2w^{d-1}\sum b_jw^{2j}$ and $u=v^2$. The real estimate following \eqref{eq:real} now gives \eqref{eq:ct} since $q_f/\ell_f=p_f$. The leading coefficient is positive.
\end{proof}

The continuation in the next steps uses the convergent series in \eqref{eq:germ}. Neither asymptotic expansion in inverse powers needs to converge.

\section{Recovering the sequence from poles}\label{sec:poles}

Define the polar body $P_f^\circ=\{y:h(y)\le1\}$ and set
\[
 T_f=\ell_f\int_{\R^d}e^{-h(y)}\dd y=\ell_f d!\vol(P_f^\circ)>0 .
\]
The second identity follows by integrating the sublevel volumes $u^d\vol(P_f^\circ)$ against $e^{-u}\dd u$ for $u>0$.

\begin{proposition}\label{prop:poles}
The function $Z_f$ continues meromorphically to $\C$ with poles of order at most $d$ in a locally finite subset of the nonpositive rationals. On each closed vertical strip with bounded real parts it has polynomial growth as $|\Im s|\to\infty$. For every integer $n\ge0$,
\begin{equation}\label{eq:poles}
 \lim_{s\to-n}(s+n)^d Z_f(s)=T_f C_f(n).
\end{equation}
In particular the pole at zero has order exactly $d$.
\end{proposition}

\begin{proof}
Split $\R^d$ into the cones on which a specified vertex $a_0$ of $P_f$ attains the maximum in $h$. Each is cut out by homogeneous integral inequalities. Its section at $h=1$ is a compact rational polytope since $h$ is positive off zero. Triangulate this section using rational vertices, for example by recursively coning triangulated faces to their barycenters. Taking cones and clearing denominators gives simplicial cones with linearly independent integral generators $v_1,\dots,v_d$. Boundaries can be discarded.

On one such cone use
\[
 y=-\sum_j v_j\log t_j,\quad 0<t_j<1,\qquad h_j=h(v_j)\in\Z_{>0}.
\]
Let $V$ have columns $v_j$. The contribution to $Z_f(s)$ is
\begin{equation}\label{eq:cone}
 \ell_f|\det V|\int_{(0,1)^d}\Bigl(\prod_j t_j^{s h_j-1}\Bigr) Q(t)^{-s}\dd t,
 \qquad Q(t)=\sum_{a\in A} c_a\prod_j t_j^{\langle a_0-a,v_j\rangle}.
\end{equation}
The exponents in $Q$ are nonnegative integers and $Q\ge c_{a_0}>0$ on the closed cube.

Here are the details of the continuation. For $\Re s>-M$ choose integers $N_j>Mh_j$ and expand in each variable by its Taylor operator of degrees $0,\ldots,N_j-1$ at zero plus its remainder. These operators commute in different variables. For each Taylor variable, integration of a term of degree $k$ supplies the factor $(s h_j+k)^{-1}$. For each remainder variable the integral form of the remainder extracts $t_j^{N_j}$. The remaining derivatives of $Q^{-s}$ are bounded by a fixed power of $1+|s|$ on any bounded strip of real parts, by the chain rule and the positive lower bound on $Q$. The mixed remainders therefore converge locally uniformly after integration in their variables. This establishes the continuation, the order bound and the asserted growth.

At $s=-n$ choose $M>n$. Order $d$ requires all $d$ Taylor variables and degree $n h_j$ in each. In $Q^n$ these degrees occur exactly when the $n$ original exponents sum to a vector orthogonal to every $v_j$, hence sum to zero. The coefficient is $C_f(n)$, also for $n=0$. The factor left after taking the limit is
$\ell_f|\det V|/\prod_j h_j$, the integral of $\ell_f e^{-h(y)}$ on that cone. Summation proves \eqref{eq:poles}.
\end{proof}

\begin{corollary}\label{cor:prop}
If $Z_f=\lambda Z_g$ for a constant $\lambda>0$, then the dimensions and all constant terms agree.
\end{corollary}
\begin{proof}
The order at zero fixes $d$. Divide the limit in \eqref{eq:poles} by the limit at zero.
\end{proof}

\section{Proof of sparse reconstruction}

\subsection{Discrete data}
Assume condition (i) of Theorem~\ref{th:main}. Along the specified indices, both lattice periods $p_f,p_g$ divide $n$. By \eqref{eq:ct} the $n$th roots determine $\mu$, and the power of $n$ in the leading term determines $d$. With these fixed, the first unequal pair $p_f b_j(f)$ and $p_g b_j(g)$ would give a difference of fixed nonzero sign for all sufficiently large common multiples. Thus the two weighted series agree coefficient by coefficient. Lemma~\ref{lem:rho} and real analytic continuation on the connected interval $(0,\infty)$ give
\[
 p_f\rho_f(u)=p_g\rho_g(u)\qquad(u>0).
\]
The map from $u$ back to the original level is $u\mapsto\mu e^u$ for both polynomials. Hence $p_f\nu_f=p_g\nu_g$ and $p_f Z_f=p_g Z_g$. Corollary~\ref{cor:prop} gives (ii).

Conversely, under (ii) the positive indices are eventually precisely the multiples of $p_f$ and also of $p_g$, by Proposition~\ref{prop:torus}. This gives (i) and $p_f=p_g$, so the preceding argument gives (iii). Thus the factor $p_f$ cancels, leaving precisely the support-lattice normalization in \eqref{eq:measure}.

\subsection{Mellin data}
Condition (iii) implies (iv) and (v). In (iv), an unbounded set of coincidences determines successively $\mu,d$ and every $b_j$ by \eqref{eq:real}, as in the discrete argument. This gives (iii). A bounded infinite set has an accumulation point in $[0,\infty)$. Meromorphicity at zero and holomorphy on the positive axis imply identity, by clearing a possible pole before applying the identity theorem. This gives (ii) by Corollary~\ref{cor:prop}. That corollary also gives (ii) directly from (iii).

\subsection{Laplace data}
At infinity the same reasoning applies with the ordinary level increment $v=f(e^y)-\mu$. Its density at $v>0$ is
\[
 \frac{\rho_f(\log(1+v/\mu))}{\mu+v}.
\]
Near zero this is $v^{\alpha-1}$ times a convergent power series with positive constant coefficient. Integrating against $e^{-tv}$ gives the expansion of $e^{t\mu}K_f(t)$ as in \eqref{eq:real}. Unbounded coincidences thus determine $\mu,d$ and the density. An interior accumulation point gives identity by holomorphy and hence also unbounded coincidences.

Finally, consider coincidences approaching zero. Suppose the sequences differ and set $D(s)=\Gamma(s)(Z_f(s)-Z_g(s))$. We claim that $D$ has a pole.

Indeed, if the dimensions or the leading coefficients at zero differ, there is a pole at zero. Otherwise \eqref{eq:poles} supplies a pole at $-n$ for any differing term. The gamma factor has a simple pole with nonzero residue there. All poles are real, nonpositive and locally finite. Let $-\beta$ be the rightmost pole and take $\delta>0$ small enough that the strip $-\beta-\delta\le\Re s<-\beta$ contains none.

For $b>0$, Mellin inversion gives
\[
 K_f(t)-K_g(t)=\frac{1}{2\pi i}\int_{b-i\infty}^{b+i\infty} D(s)t^{-s}\dd s .
\]
For clarity, the scalar inversion for $e^{-x}$ follows by Fourier inversion of $w\mapsto e^{bw-e^w}$, with transform $\Gamma(b+i\tau)$ using the positive sign in the Fourier exponent. Repeated integration by parts gives decay faster than any power of $|\tau|$ uniformly for $b$ in compact positive intervals. The gamma recurrence extends the estimate to any bounded strip for $|\tau|\ge1$. Absolute convergence using $Z_f(b)$ and $Z_g(b)$ justifies the integral interchange.

By Proposition~\ref{prop:poles} the horizontal pieces vanish when we shift the line to $-\beta-\delta$. The new vertical integral is $O(t^{\beta+\delta})$ as $t\downarrow0$. The residue gives
\[
 K_f(t)-K_g(t)=t^\beta P(\log(1/t))+O(t^{\beta+\delta}),
\]
where $P$ is a nonzero real polynomial. For a pole of order $m$, its leading coefficient is the coefficient of $(s+\beta)^{-m}$ divided by $(m-1)!$. The result has a fixed nonzero sign for small $t$, contradicting the assumed coincidences. This proves (v) implies (ii), completing Theorem~\ref{th:main}.\hfill$\square$

\begin{example}[A two-dimensional check]\label{ex:check}
Let $f(x,y)=x+y+1/(xy)$. Here $\ell_f=1$ and $p_f=3$, since the two difference vectors $(2,1),(1,2)$ generate a lattice of index three. A constant term requires equal multiplicities of the three monomials, so
\[
 C_f(3m)=\frac{(3m)!}{m!^3},\qquad C_f(3m+1)=C_f(3m+2)=0.
\]
Independently, the substitution $U=x^2y$, $V=xy^2$ has logarithmic Jacobian three and gives
\[
 Z_f(s)=\frac13\int_0^\infty\int_0^\infty
 \frac{(UV)^{s/3}}{(1+U+V)^s}\frac{dU}{U}\frac{dV}{V}
 =\frac{\Gamma(s/3)^3}{3\Gamma(s)}.
\]
The last step follows by writing $(1+U+V)^{-s}$ as the gamma integral of $e^{-r(1+U+V)}r^{s-1}/\Gamma(s)$ and integrating first in $U,V$. Thus at $-3m$ the double-pole coefficient is $9 C_f(3m)$, while at the other negative integers the function has a zero. Stirling's formula gives
\begin{align*}
 3^s Z_f(s)&=\frac{2\pi\sqrt3}{s}\left(1+\frac{2}{3s}+O(s^{-2})\right),\\
 3^{-n}C_f(n)&=\frac{3\sqrt3}{2\pi n}\left(1-\frac{2}{3n}+O(n^{-2})\right)
 \qquad(3\mid n).
\end{align*}
Both the change of sign and the factor $3/(2\pi)^2$ agree with \eqref{eq:real} and \eqref{eq:ct}. Substituting $x^2,y^2$ for $x,y$ changes $\ell_f$ to four and $q_f$ to twelve, with both normalized formulas unchanged.
\end{example}

\section{Separation and finite data}\label{sec:jet}

Two distinct sequences can meet at positive values only finitely often. We refine this statement by bounding the order of the first discrepancy when the supports are prescribed.

\begin{theorem}\label{th:finite}
Fix two finite supports $A,B$ satisfying the interior hypothesis. For polynomials with these supports and unequal sequences, consider $n$ tending to infinity through multiples of $\operatorname{lcm}(p_f,p_g)$. If the minima or dimensions differ, the leading terms in \eqref{eq:ct} distinguish them. Otherwise there are a real $c\ne0$ and an integer $0\le j\le J(A,B)$ such that
\[
 C_f(n)-C_g(n)=c\,\mu^n n^{-d/2-j}(1+O(n^{-1})).
\]
The integer $J(A,B)$ is independent of the positive coefficients.
\end{theorem}

\begin{proof}
For an individual pair the conclusion without the uniform bound follows from \eqref{eq:ct} and the proof of Theorem~\ref{th:main}. To get uniformity we express all coefficients as polynomials in a fixed finite list of quantities.

Use the tilted probabilities $\pi_a$ of Proposition~\ref{prop:torus} and put $S=\sum_a\pi_a aa^{\mathsf T}$. The mean is zero, so $S$ is the positive definite Hessian at the minimum. The homogeneous terms $G_k$ of degree $k$ in
\[
 G(y)=\log\left(\sum_a\pi_a e^{\langle a,y\rangle}\right)
 =\tfrac12 y^{\mathsf T} S y+\sum_{k\ge3}G_k(y)
\]
have coefficients polynomial in the $\pi_a$ by the formal logarithm at constant term one. Let $U$ be a centered Gaussian vector with covariance $S^{-1}$. Then
\begin{equation}\label{eq:gauss}
 \Gamma(\alpha+j)b_j=
 \frac{\ell_f(2\pi)^{d/2}}{\sqrt{\det S}}
 \mathbb E\left([z^{2j}]\exp\left(-\sum_{k=3}^{2j+2} z^{k-2}G_k(U)\right)\right).
\end{equation}
To verify this independent coefficient formula, put $y=x/\sqrt{s}$ in the centered real integral in \eqref{eq:real}. On $|x|\le\log s$, truncating $G$ at degree $2j+2$ gives an exponent error $O(s^{-j-1/2}(1+\log s)^{2j+3})$. Expanding the remaining exponential through order $2j$ in $s^{-1/2}$ gives an error bounded by $s^{-j-1/2}$ times a fixed polynomial in $\log s$, after extracting the Gaussian. The scaled annulus up to a fixed small original radius contributes less than any inverse power by the positive quadratic lower bound. Outside that radius $G$ has a positive lower bound and $e^{-G}$ is integrable. Odd powers integrate to zero by parity. Integrating each retained coefficient gives \eqref{eq:gauss} by uniqueness of the expansion.

Gaussian moments are polynomials in the covariance entries, by expanding $\mathbb E e^{\langle t,U\rangle}=\exp(t^{\mathsf T}S^{-1}t/2)$. Thus for fixed supports and common dimension the differences
\[
 \Gamma(\alpha+j)\bigl(p_f b_j(f)-p_g b_j(g)\bigr)
\]
are evaluations of polynomials in finitely many real variables, namely the two lists of tilted weights, inverse Hessian entries and inverse square roots of determinants. Treating these as independent variables only enlarges the space of evaluations. By the Hilbert basis theorem the ideal generated by the differences is generated by a finite initial segment. Vanishing of that segment forces all the differences to vanish, proving the bound.
\end{proof}

For comparison, a direct use of the same ideal argument on $C_f(n)-C_g(n)$ shows that a finite initial segment of the \emph{exact} sequence suffices for fixed supports. Theorem~\ref{th:finite} bounds the order in an \emph{asymptotic} comparison. Neither argument gives a numerical bound here. The constants in the error estimates can depend on the coefficients.

\begin{example}[An isolated positive crossing]\label{ex:cross}
Let $f(x)=2+x+x^{-1}$ and $g(x)=f(x)^2/6$. Both indices are one. The substitution $u=x/(1+x)$ gives
\[
 Z_f(s)=\int_0^1 u^{s-1}(1-u)^{s-1}\dd u,\qquad Z_g(s)=6^s Z_f(2s).
\]
Thus $Z_f(1)=Z_g(1)=1$, although $C_f(1)=2$ and $C_g(1)=1$. A single Mellin value can lose information even for symmetric polynomials.
\end{example}

\section{Return probabilities without interior assumptions}

\begin{corollary}\label{cor:walk}
For any two finite-range walks with independent identically distributed increments on integer lattices, agreement of positive return probabilities at infinitely many common times implies agreement at every time. Here a return means being at the starting point, with no first-return restriction. More generally, for any two Laurent polynomials with positive coefficients the set of indices where their constant terms of powers agree is eventually periodic.
\end{corollary}

\begin{proof}
For each step law take its generating polynomial. Multiplication of the generating polynomials gives convolution, so the constant terms are the required probabilities. The following argument works with arbitrary positive coefficients.

If $0$ is outside the Newton polytope, no nonempty list of exponents can sum to zero. Otherwise take the smallest face containing $0$. Every list summing to zero lies entirely in this face, since its average lies there. Discard the other terms. The origin is now in the relative interior. Choosing a basis of the lattice generated by the retained exponents gives the interior hypothesis in its rank, without changing constant terms. In rank zero the sequence is $c^n$ for a positive constant $c$. Two such sequences agreeing at one positive index agree everywhere. A rank-zero sequence and one of positive rank cannot agree at infinitely many positive entries, by the exponential rate and the factor $n^{-d/2}$ in \eqref{eq:ct}. Apply Theorem~\ref{th:main} in the remaining case.

Unless all terms agree, eventually only simultaneous zeros remain. For each polynomial the positive indices eventually form the multiples of a fixed positive integer, or are empty. Their common zero set is therefore eventually periodic.
\end{proof}

This is a special zero-set statement for differences of two sequences. For a different sufficient condition on polynomial recurrences, see Bell, Burris and Yeats \cite[Theorem 1.3]{BBY}. The argument here instead uses positivity to locate the dominant points of the Fourier integral. General signed weights can lose that property.

\begin{example}[Both lattice factors]\label{ex:period}
For $f(x)=x+x^{-1}$ and $g(x)=x^3+x^{-3}$ the support indices are $1,3$ and the difference indices are $2,6$. Both $p$'s are two. The common even terms are $\binom{2m}{m}$ at $n=2m$, and all odd terms vanish. The normalized measures agree by substitution. Multiplying $g$ by two preserves every odd coincidence but removes every positive coincidence.
\end{example}

\section{Martin sequences and graph periods}\label{sec:graphs}

Let $G$ be a finite connected graph with $m=2h\ge2$ edges and $h+1$ vertices, so its loop number is $h$. Parallel edges are distinguished. Write $r(S)$ for the maximum number of edges of a forest in $S$. Assume
\begin{equation}\label{eq:primitive}
 2r(S)>|S|\qquad(\varnothing\ne S\subsetneq E(G)).
\end{equation}
Use the complementary spanning-tree polynomial and a projective chart
\[
 \Psi_G(x)=\sum_T\prod_{e\notin T}x_e,\qquad
 f_G(x)=\left.\frac{\Psi_G(x)^2}{\prod_{e=1}^m x_e}\right|_{x_m=1}.
\]
The quotient is homogeneous of degree zero. Define the unnormalized integral
\[
 I_G(s)=\int_{\R^{m-1}} f_G(e^y)^{-s}\dd y,\qquad
 \mathcal P(G)=I_G(1)
 =\int_{(0,\infty)^{m-1}}\frac{dx_1\cdots dx_{m-1}}{\Psi_G(x_1,\ldots,x_{m-1},1)^2}.
\]
For a permutation $\sigma$ of the edges let $S_j$ be its first $j$ edges. In this normalization the Hepp bound \cite{Panzer} is
\[
 \mathcal H(G)=\sum_\sigma\prod_{j=1}^{m-1}\frac1{2r(S_j)-j}.
\]
Let $M_n(G)$ count unordered partitions into $2n$ spanning trees of the multigraph obtained by making $n$ labeled copies of each edge of $G$. For a decompletion $G=\Gamma-v$ of a loopless four-regular graph, this is the Martin invariant of the graph obtained by multiplying all edge multiplicities of $\Gamma$ by $n$, by \cite[Theorem 1.3]{PY}. The argument below works directly with this partition count.

\begin{lemma}\label{lem:graph}
The origin is interior to $P_{f_G}$, and $D_{f_G}=\Z^{m-1}$. Moreover
\begin{equation}\label{eq:graph}
 Z_{f_G}(s)=I_G(s),\quad T_{f_G}=\mathcal H(G),\quad
 C_{f_G}(n)=\frac{(2n)!}{(n!)^m}M_n(G)\qquad(n\ge1).
\end{equation}
\end{lemma}
\begin{proof}
Order the log coordinates increasingly, including $y_m=0$. Put $u_j=y_{\sigma(j+1)}-y_{\sigma(j)}$. The linear change from the chart to these gaps has integral inverse by summing differences from the fixed coordinate, hence has absolute determinant one. For a tree $T$ the linear form from its complementary monomial squared divided by the edge product is
\[
 \sum_{e\notin T} y_e-\sum_{e\in T}y_e
 =\sum_{j=1}^{m-1}(2|T\cap S_j|-j)u_j .
\]
The greedy procedure that accepts an edge unless it creates a cycle gives a maximal forest at every prefix, hence $|T\cap S_j|=r(S_j)$ simultaneously. Mixed terms in the square give averages of two linear forms. The support function is therefore $\sum_j(2r(S_j)-j)u_j$. It is strictly positive in every nonzero direction by \eqref{eq:primitive}, which by separation implies the interior condition. Integrating its negative exponential on each gap orthant gives the displayed Hepp sum before lattice normalization.

To check the lattice, join two edges in an auxiliary graph if a spanning tree can exchange one for the other. Any two spanning trees are connected by exchanges, since adding an edge of a target tree creates a cycle from which an edge outside the target can be removed. If the auxiliary graph were disconnected, every tree would have the same count in a fixed nonempty proper component. Before dropping coordinate $m$, all exponent vectors of the quotient would then satisfy a second independent affine equation besides total sum zero. This contradicts the interior condition after projection. Each exchange gives a difference of two unit vectors up to sign in the support differences, by fixing the other tree in the square. Connectivity gives the whole lattice of zero-sum vectors, which projects onto $\Z^{m-1}$. Thus $\ell_{f_G}=p_{f_G}=1$.

Finally, by homogeneity the constant term in the chart equals the coefficient of $(\prod_e x_e)^n$ in $\Psi_G^{2n}$. Each ordered list of $2n$ trees counted there uses each edge $n$ times, because it omits it $n$ times. Assigning its $n$ copies to the occurrences gives $(n!)^m$ choices. Each partition of the labeled copies has $(2n)!$ orders. This proves the last identity, also given in the tree convention by \cite[Corollary 5.20]{PY}.
\end{proof}

\begin{corollary}\label{cor:martin}
For graphs satisfying \eqref{eq:primitive}, agreement of $M_n$ at infinitely many common positive indices, agreement at every index, and agreement of $I_G(s)$ at infinitely many distinct positive real arguments are equivalent. Each implies equality of periods and Hepp bounds.
\end{corollary}
\begin{proof}
Since $p_{f_G}=1$, the counts are eventually positive. By \eqref{eq:ct}, \eqref{eq:graph} and Stirling's formula,
\[
 \lim_{n\to\infty}\frac{\log M_n(G)}{n\log n}=m-2 .
\]
Thus sparse Martin agreement first fixes $m$, after which the conversion to constant terms is common. Conversely, equality of the Mellin families fixes $m-1$ by the pole at zero. Now apply Theorem~\ref{th:main} and Lemma~\ref{lem:graph}, evaluating at one and taking the leading coefficient at zero.
\end{proof}

In the normalization of \cite[p.~35]{Slides}, $A_n=M_n/(n!)^{m-2}$. Equation \eqref{eq:graph} reads $C_{f_G}(n)=\binom{2n}{n}A_n$. Thus infinitely many equal $A_n$ also suffice, even without knowing the common edge count in advance. This is a uniqueness statement. It makes no assertion about an Ap\'ery limit.

\paragraph{A consequence of the five-twist identity.}
Suppose two graphs in this class are related by the unweighted four-dimensional five-twist of Schnetz \cite[Definition 4]{Schnetz}. We use his weighted period identity \cite[Theorem 5]{Schnetz} as an external input for this application only. The same reflection works in dimension $D=4k$, $k\ge1$ integral, with $\lambda=D/2-1$ and every weight $\nu=k/(2k-1)$. Indeed both sides of the internal face condition $\sum\nu_e=(N-2)D/(2\lambda)$ scale by $\nu$ from dimension four. The boundary weight equalities scale by the same factor. The power-counting conditions scale by $k$ since both $\lambda\nu$ and $D/2$ scale by $k$. The planar incidence conditions do not change. By \cite[(7)]{Schnetz}, the resulting weighted period is
\[
 \frac{\Gamma(2k)}{\Gamma(k)^m}I_G(k)
\]
because $\lambda(1-\nu)=k-1$. The edge count is unchanged, so these integer values agree. Corollary~\ref{cor:martin} gives equality of the entire Martin sequences.

\paragraph{What remains open.}
Two graphs with unequal Martin sequences have at most finitely many positive Mellin coincidences. A finite set could still contain $1$. The reverse implication from one equal graph period to equal Martin sequences in \cite[Conjecture 1.10]{PY} is left open. Example~\ref{ex:cross} shows why any proof based on the general Laurent setting alone would need an additional graph property.

\paragraph{Acknowledgment.}
Christopher D. Long directed the investigation. OpenAI Codex developed the arguments, searched the literature and prepared the manuscript.

\end{document}